\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,hmargin=27mm,top=24mm,bottom=24mm]{geometry}
\usepackage{amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{26,72,105}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Elliptic Noether-Lefschetz classes and the pure cohomology of A\string_g in degree 2g-2},pdfauthor={Roy van Rijn},
  pdfsubject={Lowest weight cohomology of the moduli space of principally polarized abelian varieties},
  pdfkeywords={Noether-Lefschetz cycles, Siegel modular varieties, modular symbols, Hecke operators, intersection cohomology, Chow groups}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\A}{\mathcal A}
\newcommand{\IH}{\mathrm{IH}}
\newcommand{\Sat}{\mathrm{Sat}}
\newcommand{\RH}{\mathrm{RH}}
\newcommand{\NL}{\mathrm{NL}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\HH}{\mathfrak H}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\GL}{\mathrm{GL}}
\allowdisplaybreaks[1]
\title[Elliptic Noether--Lefschetz classes]{Elliptic Noether--Lefschetz classes and the pure
cohomology of \(\mathcal A_g\) in degree \(2g-2\)}
\author{Roy van Rijn}
\urladdr{https://orcid.org/0009-0000-2808-0645}
\subjclass[2020]{Primary 14K10; Secondary 11F67, 14C30, 11F46, 14C25}
\keywords{Noether--Lefschetz cycles, Siegel modular varieties, modular symbols,
Hecke operators, intersection cohomology, Chow groups}
\begin{document}
\begin{abstract}
We prove the dimension conjecture of Garc\'ia, Greer and Iribar L\'opez
for elliptic Noether--Lefschetz classes on the moduli space of principally
polarized abelian varieties in every genus \(g\ge2\). Let \(s\) be the
dimension of the space of level-one cusp forms of weight \(2g\).
The classes counting elliptic homomorphisms of degrees \(1,\ldots,s\)
and the square-free Hodge monomials of codimension \(g-1\) form a basis
of the lowest weight part of rational cohomology in degree \(2g-2\).
Restriction from Satake intersection
cohomology is an isomorphism onto this space. We construct compact tests
in a rank-two cusp that turn the elliptic classes into Hecke periods at
\(2g-2\). Absolute convergence of the Euler product there gives independence
modulo tautological classes in both parities. We also prove modularity in the
rational Chow ring in genera four and five. Quartic theta expansions
give the genus-four product class \(20\lambda_3\). In genus five,
using finite generation on an open set due to Carasca and Redigolo,
we prove injectivity of the cycle map through codimension four and
obtain the product class \(11\lambda_4\).
\end{abstract}
\maketitle

\section{Elliptic classes and modular forms}

When does an elliptic factor leave a cohomology class that cannot be
expressed in the Chern classes of the Hodge bundle? For the product
\(\A_1\times\A_{g-1}\to\A_g\) the answer is \(g=6\) and every \(g\ge8\).
Allowing the elliptic factor to occur up to isogeny gives a basis for
all the extra classes of lowest weight in the same degree.

Here \(\A_g\) is the complex moduli stack of principally polarized
abelian varieties of dimension \(g\). We write
\[
 H^k_{\rm pure}(\A_g)=W_kH^k(\A_g,\Q),\qquad
 \RH^*(\A_g)=\Q[\lambda_1,\ldots,\lambda_g]\subset H^*(\A_g,\Q),
\]
where \(\lambda_i\) is the \(i\)-th Chern class of the Hodge bundle.
The two spaces agree in degrees below \(2g-2\)
\cite[Appendix, Theorem 33]{HT}, \cite[\S1.2]{GGL}.
For \(d>0\), let \(Z_{g,d}\) be the class obtained by pushing forward
the fundamental class of the stack of homomorphisms \(u:E\to A\)
from an elliptic curve such that \(u^\dagger u=[d]\), with \(u^\dagger\)
the adjoint for the principal polarizations. The map forgetting \(E,u\)
is proper of codimension \(g-1\) \cite[\S1.2]{GGL}. For \(d=1\)
it is the ordered product map above. For general \(d\) we count
\emph{all} maps up to source isomorphism, including those with a
nontrivial kernel. Put
\[
 Z_{g,0}=\frac{(-1)^g}{24}\lambda_{g-1},\qquad
 \NL_g=\langle Z_{g,d}:d\ge0\rangle_{\Q}.
\]
Write \(M_k,S_k\) for the modular and cusp forms of weight \(k\)
for \(\SL_2(\Z)\) over \(\C\), with rational structures given by
Fourier expansions. Denote the coefficient functionals by \(a_d\).

\begin{theorem}\label{thm:main}
For \(g\ge2\), put \(N=2g-2\) and \(s=\dim S_{2g}\).
Restriction induces an isomorphism
\begin{equation}\label{eq:pure}
 \IH^N(\A_g^{\Sat},\Q)\ \xrightarrow{\ \sim\ }\ H^N_{\rm pure}(\A_g)
 =\RH^N(\A_g)\oplus\bigoplus_{d=1}^s\Q Z_{g,d}.
\end{equation}
This space has Hodge type \((g-1,g-1)\) and dimension
\(p_{\rm dist}(g-1)+s\), where \(p_{\rm dist}(m)\) counts partitions
into distinct positive parts. Moreover,
\begin{equation}\label{eq:dual}
 M_{2g}(\Q)^\vee\xrightarrow{\ \sim\ }\NL_g,\qquad
 a_d\longmapsto Z_{g,d}\quad(d\ge0).
\end{equation}
Thus \(Z_{g,0},\ldots,Z_{g,s}\) form a basis of \(\NL_g\),
of dimension \(1+\lfloor g/6\rfloor-\mathbf 1_{g\equiv1\bmod6}\),
and \(\NL_g\cap\RH^N(\A_g)=\Q\lambda_{g-1}\).
\end{theorem}

This proves Conjecture 2 of Garc\'ia--Greer--Iribar L\'opez
\cite[p.~3]{GGL}. Their Theorem A gives the surjection in
\eqref{eq:dual} by cohomological modularity. See also
\cite[Theorem 1.1]{Y} and the account of the independent work of
Cheek, Tamura and Xia in \cite[p.~3]{GGL}. Under Maeda's conjecture
their Theorem B reduces injectivity for \(s>0\) to finding one
non-tautological class. Corollary B.1 proves the conjecture for
\(g=2,3,4,5,6,7,12\) and even \(16\le g\le6000\).
They also state the bound \(s\) for the dimension of the pure quotient
\cite[p.~3 and Remark 4.2]{GGL}. We give the uniform calculation,
including the odd-genus sign, in Section~\ref{sec:upper}.
For the Chow question in \cite[Conjecture 1]{GGL}, periods alone
cannot distinguish rational equivalence from homological equivalence.
In Section~\ref{sec:chow} we give a separate algebraic proof in genus
four using quartics off the Jacobian locus. Section~\ref{sec:five}
proves the genus-five case by a decomposition of the diagonal
and explains why this finiteness argument cannot work in all genera.

\subsection*{The period that detects every eigenform}
The main point is to separate the cusp forms without any assumption
on their Hecke orbits. We use a family of period matrices in which a
binary block grows while a general abelian variety of dimension \(g-2\)
stays fixed. Changes of marking in this family act by constant matrices
on the Hodge bundle, so its Chern classes vanish there. The elliptic
lattices, on the other hand, cut out geodesics on a modular curve.
Integrating in the remaining directions gives the following formula.
We normalize \(T_d\) by \(a_1(T_df)=a_d(f)\).

\begin{theorem}\label{thm:direct}
Let \(g\ge4\). For each \(f\in S_{2g}\) there is a linear functional
\(\mathcal P_f\) on \(H^N(\A_g,\C)\), given by a compactly supported
current, which vanishes on \(\RH^N(\A_g)\) and satisfies
\begin{equation}\label{eq:period}
 \mathcal P_f(Z_{g,d})=\int_0^{i\infty}(T_df)(z)z^{2g-3}\,dz
 \qquad(d\ge1).
\end{equation}
\end{theorem}

Why this power of \(z\)? A central modular symbol, as in Petersen's
genus-two Gysin calculation with local coefficients
\cite[\S\S5.4--5.5]{P}, uses equal powers of two linear factors.
Here the binary block gives one of each. Each of the \(g-2\) fixed
coordinates gives \emph{two more copies of the same factor}.
The exponents are therefore \(1\) and \(2g-3\).
For a normalized eigenform the period is a nonzero constant times
\(a_d(f)L(f,2g-2)\). The Euler product converges absolutely there,
whereas the central value at \(g\) vanishes by inversion for odd \(g\).

For example, \(S_{18}\) is spanned by \(\Delta E_6=q-528q^2+\cdots\).
In genus nine the test, scaled to take value one on the product,
takes value \(-528\) on \(Z_{9,2}\). The product supplies a seventh
class alongside the six distinct-part monomials of codimension eight.
We first deduce independence from the period formula, then prove
the formula by computing the oriented normal determinant.

\section{From periods to independence}\label{sec:rank}

\begin{proposition}\label{prop:rank}
For every \(g\ge2\) the images of \(Z_{g,1},\ldots,Z_{g,s}\) in
\(H^N(\A_g,\Q)/\RH^N(\A_g)\) are linearly independent.
\end{proposition}

\begin{proof}
Write \(k=2g=12m+r_0\) with \(r_0\in\{0,4,6,8,10,14\}\), \(m\ge0\).
Take the forms \(G_{r_0}=1,E_4,E_6,E_4^2,E_4E_6,E_4^2E_6\), respectively, for the
normalized Eisenstein series \(E_4,E_6\), and set
\(\Delta=(E_4^3-E_6^2)/1728\).
The forms \(\Delta^j E_4^{3(m-j)}G_{r_0}\), \(0\le j\le m\),
start with \(q^j\). The valence formula bounds order at infinity
by \(m\). For \(r_0=14\) use the zeros forced by the stabilizers at
\(i\) and \(e^{2\pi i/3}\), costing at least \(1/2+1/3\).
Thus \(s=m\) and \(a_0,\ldots,a_s\) form a basis of \(M_k^\vee\), while
\(a_1,\ldots,a_s\) restrict to a basis of \(S_k^\vee\).
We may assume \(s>0\), hence \(g\ge6\).

Recall the level-one formula
\begin{equation}\label{eq:hecke}
 T_df(z)=d^{k-1}\sum_{ac=d}c^{-k}\sum_{b=0}^{c-1}f((az+b)/c),
 \qquad
 a_j(T_df)=\sum_{b\mid(d,j)} b^{k-1}a_{dj/b^2}(f).
\end{equation}
Here \(a,c>0\). The triangular matrices with rows \((a,b),(0,c)\)
represent all left \(\SL_2(\Z)\)-orbits of integral matrices of determinant
\(d\), by row reduction. Thus the sum transforms with weight \(k\)
by right permutation of the orbits. Summing roots of unity gives the
second formula and shows that \(T_d\) preserves cusp forms.
It gives \(T_bT_c=T_{bc}\) for coprime indices by separating divisors,
and \(T_pT_{p^j}=T_{p^{j+1}}+p^{k-1}T_{p^{j-1}}\) for primes \(p\)
and \(j\ge1\) by separating divisors containing \(p\).
In particular these operators commute.

Suppose \(\sum_{d=1}^s c_d Z_{g,d}\) is tautological and put
\(T=\sum_{d=1}^s c_dT_d\). By Theorem~\ref{thm:direct} the period
\(\int_0^{i\infty}F(z)z^{N-1}\,dz\) vanishes on the whole image
\(T S_k\). If the image is nonzero it contains a simultaneous
eigenform \(F\), since it is stable under commuting operators over
\(\C\). Indeed, pass to a proper nonzero eigenspace whenever one of
the operators acts nonscalarly. As \(a_1(T_nF)=a_n(F)\), we can
normalize \(a_1(F)=1\) and the eigenvalues are \(a_n(F)\).

Boundedness of \((\operatorname{Im} z)^{k/2}|F(z)|\) and Fourier
inversion at height \(1/n\) give \(a_n(F)=O_F(n^g)\). Since \(N>g+1\),
termwise Mellin integration is absolutely convergent and yields
\[
 \int_0^{i\infty}F(z)z^{N-1}\,dz
 =\frac{i^N\Gamma(N)}{(2\pi)^N}
   \prod_p(1-a_p(F)p^{-N}+p^{k-1-2N})^{-1}\ne0.
\]
Indeed the Hecke recurrence gives each reciprocal as the convergent
prime-power series, and both error terms in the denominator are summable
over primes. This contradiction gives \(T=0\). Applying \(a_1\) now
gives \(\sum c_da_d=0\) on \(S_k\), forcing every \(c_d=0\).
\end{proof}

\subsection*{The coefficient map}
Theorem A of \cite{GGL} puts \(\sum_{d\ge0} Z_{g,d}q^d\) in
\(M_{2g}\otimes H^N(\A_g,\C)\). In their proof, integration over the
compactified elliptic factor in \cite[Theorem 3.6, (25)]{GGL}
gives \(Z_{g,0}\) since \(\int_{\overline{\A}_1}\lambda_1=1/24\).
The triangular rational basis above gives rationality of the tensor.
Thus \eqref{eq:dual} is a well-defined surjection. By
Proposition~\ref{prop:rank} the inverse image of the tautological
subspace is \(\Q a_0\). The square-free monomials in
\(\lambda_1,\ldots,\lambda_{g-1}\) form a basis of \(\RH^*(\A_g)\)
by \cite[Theorem 13]{GKT}, so \(\lambda_{g-1}\ne0\).
This proves injectivity and the intersection assertion.
In particular \(Z_{g,1}\) is non-tautological precisely when \(s>0\).

\section{A compact test in a rank-two cusp}\label{sec:test}

Let \(\HH_j\) denote Siegel space, \(\HH=\HH_1\) and
\(\Gamma=\SL_2(\Z)\). In the next two sections \(r=g-2\ge2\) and
\(N=2r+2\). We construct the test by pairing two closed one-forms
on the modular curve. The first comes from \(f\), the second by
averaging in the fibres of a family over that curve.

\subsection{The form from the cusp form}
Let \(V_N=\operatorname{Sym}^N\C^2\) with the column action, and put
\[
 \nu_f=f(z)\binom{z}{1}^{\!N}\,dz .
\]
This closed form satisfies \(\gamma^*\nu_f=\gamma\nu_f\) by weight
\(N+2\). We need a compactly supported representative that preserves
integrals between rational cusps. High at infinity the primitive
\(I(z)=\int_{i\infty}^z\nu_f\) tends to zero by exponential decay
in a vertical strip. It transforms linearly under the cusp stabilizer,
as follows by translating the path and taking its upper endpoint to
infinity. Multiply \(I\) by a smooth height cutoff equal to one high
in the cusp and zero near the lower edge of the horoball.
Transport the product equivariantly to the disjoint translates of
the horoball and extend by zero, obtaining \(\widetilde I\). Then
\[
 \omega_f=\nu_f-d\widetilde I
\]
is closed and compactly supported modulo \(\Gamma\). Its integral on
every geodesic between rational cusps equals that of \(\nu_f\), since
\(\widetilde I\) tends to zero at both ends.

\subsection{The family}
Fix \(T\in\HH_r\) whose abelian variety has no elliptic subvariety.
Such \(T\) exist since each rational symplectic two-plane cuts out
a proper analytic locus, given after a real symplectic change by
vanishing of the first off-diagonal block. There are countably many
planes. For \(z=u+iy\in\HH\), let
\[
 Q_z=y^{-1}\begin{pmatrix}|z|^2&u\\u&1\end{pmatrix},\qquad
 h_B=\begin{pmatrix}I_2&B\\0&I_r\end{pmatrix},\qquad
 S_0=\begin{pmatrix}X&P\\P^t&0\end{pmatrix}.
\]
Here \(B,P\) are real \(2\times r\) matrices and \(X\) is symmetric
of size two. For height \(H>0\) put
\begin{equation}\label{eq:family}
 \Phi_H(z,B,P,X)=S_0+h_B\operatorname{diag}(iH Q_z,T)h_B^t
 =\begin{pmatrix}X+iH Q_z+BTB^t&P+BT\\P^t+TB^t&T\end{pmatrix}.
\end{equation}
The real group \(U\) acting by this congruence and translation has law
\[
 (B,P,X)(B',P',X')=(B+B',P+P',X+X'+BP'^t+P'B^t).
\]
Its integral left quotient \(D=U(\Z)\backslash U\) is compact.
Unit cubes, reducing \(B,P\) first and then the three entries of \(X\),
give Haar probability \(d\mu\). Both translations are triangular with
Jacobian one. The group \(\Gamma\) acts by
\[
 (z,B,P,X)\longmapsto(\gamma z,\gamma B,\gamma P,\gamma X\gamma^t).
\]
This preserves the lattice and the measure. As
\(Q_{\gamma z}=\gamma Q_z\gamma^t\), the corresponding change of
period matrix is congruence by \(\operatorname{diag}(\gamma,I_r)\).

Consequently \(\Phi_H\) gives a map from
\(\Gamma\backslash(\HH\times D)\) to \(\A_g\).
Every change of marking here is of the form
\(\Omega\mapsto k\Omega k^t+S\) with \(k\in\GL_g(\Z)\) and \(S\)
integral symmetric. On the marked torus
\(\C^g/(\Z^g+\Omega\Z^g)\) the isomorphism is \(w\mapsto kw\).
Thus the pullback of the Hodge bundle has constant transition matrices
in the frame of coordinate differentials. It is flat, and all its
positive Chern classes vanish over \(\C\).

\subsection{Averaging}
For a real column \(v\in\R^2\) and standard basis vectors \(e_j'\)
of \(\R^r\) take the left-invariant fields specified at the identity by
\[
 A:\delta X=vv^t,\qquad P_j:\delta P=v(e_j')^t,\qquad
 B_j:\delta B=v(e_j')^t .
\]
Define
\begin{equation}\label{eq:field}
 W(v^N)=A\wedge P_1\wedge B_1\wedge\cdots\wedge P_r\wedge B_r .
\end{equation}
This polynomial of degree \(2+2r=N\) defines an equivariant linear
map on \(V_N\) to vertical multivectors of degree \(N-1\).
For a smooth \(N\)-form \(\alpha\) on \(\A_g\) set
\begin{equation}\label{eq:test}
 \beta_\alpha(\xi)(v^N)=\int_D
       (\Phi_H^*\alpha)(\xi\wedge W(v^N))\,d\mu,\qquad
 \mathcal P_f(\alpha)=\int_{\Gamma\backslash\HH}
                      \langle\omega_f\wedge\beta_\alpha\rangle .
\end{equation}
Here \(\xi\) is tangent to \(\HH\), and \(\beta_\alpha\) takes values
in \(V_N^\vee\). We use the complex orientation and one ordinary
fundamental domain. Equivalently, integrate on a torsion-free level
and divide by its index in the effective group. The change of variables
on \(D\) gives equivariance, also for the central sign.

\begin{lemma}\label{lem:direct}
The current \(\mathcal P_f\) has compact support and vanishes on exact
forms. On cohomology it is independent of \(H\) and annihilates
\(\RH^N(\A_g)\).
\end{lemma}

\begin{proof}
Allow \(j\) horizontal arguments, placed first, for forms of degree
\(N-1+j\). Then \(d\beta_\alpha=\beta_{d\alpha}\).
Indeed horizontal derivatives pass under the integral and mixed
brackets vanish. For a pure power the only nonzero vertical brackets
are \([P_i,B_j]=-2\delta_{ij}A\), whose insertion repeats \(A\).
Vertical derivatives integrate to zero by right invariance of Haar
measure. Real pure powers span after complexification.

The integral is supported over a compact subset of the modular curve
with compact fibre \(D\). It pairs the pullback with a smooth form
there, obtained by contracting vertical volume with \(W\) and pairing
with \(\omega_f\). Stokes' theorem gives the vanishing on exact forms,
also for exact pullbacks on the parameter space. This proves the
assertion about Chern classes by flatness. The same calculation with
\(H\) as one more horizontal variable proves height independence by
Stokes' theorem on a compact height interval.
\end{proof}

\section{The elliptic branches and their periods}\label{sec:wall}

We prove Theorem~\ref{thm:direct}. Fix \(d>0\) and work on compact
lifts of a neighbourhood of the support in \eqref{eq:test}.
By Lemma~\ref{lem:direct} we can take \(H\) as large as needed for this
\(d\). The functional on cohomology stays fixed. We show that each elliptic branch imposes one geodesic equation
on \(z\). All its other equations can be integrated out over \(D\).

\subsection{Which lattices occur?}
On a marked torus an elliptic map up to source isomorphism is a
rank-two sublattice on a complex line. The line modulo the sublattice
recovers the source, also for a nonsaturated sublattice.
Automorphisms over the marked target are trivial, since the difference
from the identity maps into a finite kernel. Each label occurs once.
For a fixed label a real symplectic change making the plane the first
symplectic plane gives the off-diagonal equations, hence a smooth
branch of complex codimension \(g-1\).

Write \(\Omega=X_0+iY\). The squared length of a period with real and
imaginary labels \(a_*,b_*\), meaning \(a_*+\Omega b_*\), is
\begin{equation}\label{eq:metric}
 (a_*+X_0 b_*)^tY^{-1}(a_*+X_0 b_*)+b_*^tYb_* .
\end{equation}
The alternating form on two labels is \(a_*^tb_*'-b_*^ta_*'\).
On a complex line metric area equals polarization area, hence equals
\(d\) on a fundamental parallelogram. On any compact marked chart
the metric is uniformly equivalent to the Euclidean one. Thus the
integral exterior product of a basis is bounded, giving finitely many
planes and indices and hence finitely many sublattices. We can compute
the Gysin class by adding the marked branches, using neat level and
transfer if needed.

Split \(b_*=(n,b')\) according to \eqref{eq:family}. Then
\[
 b_*^tYb_*=H n^t Q_z n+
 (b'+B^tn)^t\operatorname{Im}(T)(b'+B^tn)\ge cH\|n\|^2
\]
with \(c>0\) uniform on our lifts. The \(n\)-projection of an elliptic
lattice has rank at most one. Two independent integral images have
area at least one, forcing the original area to be at least \(cH\).
In rank zero the lower periods of the source lie in \(\Z^r+T\Z^r\).
Thus the lower coordinate projection on its complex line induces a
homomorphism to the fixed abelian variety, which must vanish. Then the lower periods
\(a+Tb'\) vanish, forcing \(a=b'=0\). Both periods would be real,
which is impossible on a complex line.

In rank one choose the kernel generator and a complementary period
with upper imaginary label \(n\ne0\). Adding a real multiple of the
first to the second leaves length at least \(\sqrt{cH}\), so the first
has length at most \(d/\sqrt{cH}\). For a period in the kernel with
lower labels \(a,b'\) the squared norm is at least
\[
 (a+\operatorname{Re}(T)b')^t\operatorname{Im}(T)^{-1}
 (a+\operatorname{Re}(T)b')+(b')^t\operatorname{Im}(T)b'
\]
by factoring \(Y\) as in \eqref{eq:family}. The lower labels therefore
vanish for large \(H\). In top and bottom blocks our basis is now
\[
 e_1=(p,0\,;\,0,0),\qquad e_2=(q,a\,;\,n,b'),\qquad p^tn=d .
\]
We have oriented the basis positively. The choices left are simultaneous
sign and \(q\bmod\Z p\). In particular \(p\) need not be primitive
in \(\Z^2\).

\subsection{The geodesic and the normal determinant}
Put \(\ell_p=(-p_2,p_1)\). Let \(s_1,s_2\) be the upper and lower parts of the complex period
of \(e_2\). The normal equations are \(\ell_p s_1=0,\ s_2=0\),
eliminating the source modulus along \(p\). On the full Siegel space
these are regular holomorphic equations since symmetric variations
send the nonzero imaginary label onto arbitrary columns. Subtract
\(\ell_p B s_2\) from the first normal. At a zero this is a complex
triangular row change of determinant one on the differential. We get
\begin{equation}\label{eq:normals}
 \begin{split}
 \ell_p(s_1-Bs_2)&=\ell_p(q+Xn+Pb'-B(a+P^tn))+iH A_M(z),\\
 s_2&=a+P^tn+T(b'+B^tn),\\
 M&=(p,(-n_2,n_1)^t),\quad A_M(z)=\ell_p Q_z n,\quad\det M=d .
 \end{split}
\end{equation}
Conversely these equations give a lattice on a complex line with
the required orientation because \(p^tn>0\). At a zero \(Q_z n\)
is a positive multiple of \(p\). Hence
\((p^tQ_z^{-1}p)(n^tQ_z n)=d^2\), bounding both integral vectors
uniformly on the compact lifts. Then \eqref{eq:normals} bounds \(a,b'\) and \(q\)
after reducing the real multiplier of \(p\) modulo one.

The equation \(A_M=0\) cuts out the geodesic oriented from \(M0\) to \(M\infty\), since
\[
 Q_{M\zeta}=M Q_\zeta M^t/d,\qquad
 A_M(M\zeta)=d\,\operatorname{Re}\zeta/\operatorname{Im}\zeta .
\]
Thus increasing \(A_M\) followed by that tangent gives the complex
orientation. The real first equation is transverse in \(X\) and
the lower equations are transverse in \(P,B\). For the latter replace
the pairs of real and imaginary rows by the pairs
\(a_j+(P^tn)_j,\ b'_j+(B^tn)_j\). The positive determinant
\(\det\operatorname{Im} T\) cancels the inverse density change.

Evaluate the ordered real, imaginary normal volume on
\(\xi,A,P_1,B_1,\ldots,P_r,B_r\). Only \(\xi\) contributes to
the first imaginary row, by \(H\,dA_M(\xi)\). The real first
row on \(A\) is \((\ell_p v)(n^tv)\). The lower paired block
on the remaining columns is \((n^tv) I_{2r}\). Left translation
of \(P_j\) also changes \(X\) by
\(Be_j'v^t+v(e_j')^tB^t\), affecting only the unused entries in
the first real row. With the row replacement just made the result is
\[
 -H\,dA_M(\xi)(\ell_p v)(n^tv)^{2r+1}.
\]
The sign comes from interchanging the first two rows. The factor \(H\)
cancels against the delta density of \(H A_M\).

To justify this use of delta densities, work on neat level. The elliptic
map space is proper over the target, so only a compact part of the
source meets the image of the compact test support. Cover this part by
finitely many embedded charts of the immersion. In its normal bundle
take a Thom form of fibre integral one and shrink it towards the zero
section. Push forward by the normal exponential map, using a partition
of unity on the source to sum the local sheets. The partition sums to
one before pushforward, so this computes the Gysin class near the test.
In each chart transversality makes the pulled-back normal equations
part of a coordinate system. Rescaling these coordinates leaves their
oriented volume times the delta density at zero, since terms with fewer
normal differentials vanish in the limit. Coincident images thus add,
and the calculation descends by transfer.

\subsection{The two lattice densities}
For fixed \(p,n\), integrate the remaining deltas over \(D\).

\begin{enumerate}
\item Put \(e=\gcd(p_1,p_2)>0\). The map
  \(\mathbb Z^2/\mathbb Zp\to e\mathbb Z\) given by \(\ell_p\)
  has fibres of size \(e\). At fixed \(P,B,a,b'\), the map
  \(X\mapsto\ell_p X n\bmod e\mathbb Z\) from the symmetric
  translation torus is onto by its nonzero differential. It is well defined since
  \(e\mid\ell_p X n\) for integral \(X\). It sends Haar probability
  to \(du/e\) on the circle of length \(e\). The sum over \(q\) in the
  real first equation therefore integrates to \(e/e=1\).
\item After that integral, sum over all \(a,b'\). Both \(P\mapsto P^tn\)
  and \(B\mapsto B^tn\) are onto on the respective tori. Each periodic
  delta has integral one, regardless of the content of \(n\).
  The cube computation is valid across faces. An integral left
  translation \((B_0,P_0,X_0)\) replaces \(a,b'\) by
  \(a-P_0^tn,b'-B_0^tn\) and \(q\) by
  \(q+B_0a-X_0n-P_0(b'-B_0^tn)\) modulo \(\mathbb Zp\). Indeed the
  homology labels transform by
  \((a_*,b_*)\mapsto(h_{B_0}a_*-S_0h_{B_0}^{-t}b_*,h_{B_0}^{-t}b_*)\)
  with \(S_0\) formed from \(X_0,P_0\).
\end{enumerate}

These Haar statements can also be applied to smooth periodic approximate
identities of unit mass. The contribution to \(\beta\) for each pair \((p,n)\) up to sign is
\begin{equation}\label{eq:wall}
 -L_M\,\delta(A_M)dA_M,\qquad
 L_M(v^N)=(\ell_p v)(n^tv)^{N-1}.
\end{equation}

\subsection{Unfolding the geodesics}
Let \(\mathcal M_d\) denote all integral matrices of determinant \(d\).
The pairs in \eqref{eq:normals} correspond to \(\mathcal M_d/\{\pm1\}\).
The effective modular group acts freely on these labels since \(M\)
is invertible, even at points with stabilizers or when geodesics
coincide. We have \(A_{\gamma M}(\gamma z)=A_M(z)\) and
\(L_{\gamma M}(\gamma v^N)=L_M(v^N)\).
In \eqref{eq:test} the order \(\omega_f\wedge\beta\) cancels the
minus sign in \eqref{eq:wall}, giving integration from \(M0\) to \(M\infty\).

Insert a compactly supported cutoff upstairs whose translates sum
to one on the support modulo the effective group. Change variables
for each label in an orbit and sum the cutoffs. The local finiteness
above and compact support along the geodesic (both ends are cusps)
justify this unfolding. Replacing \(\omega_f\) by \(\nu_f\) in
the resulting line integrals gives
\[
 \mathcal P_f(Z_{g,d})=\sum_{M\in\Gamma\backslash\mathcal M_d}
                         \int_{M0}^{M\infty} L_M(\nu_f).
\]
There is no sign multiplicity, since \(-I\in\Gamma\).
For \(M\) with bottom row \((C,D_0)\), substitute \(z=M\zeta\).
The rows of \(\operatorname{adj}(M)\) are \(n^t,\ell_p\), so
\[
 n^t\binom z1=\frac{d\cdot\zeta}{C\zeta+D_0},\qquad
 \ell_p\binom z1=\frac{d}{C\zeta+D_0}.
\]
Including the derivative of the fractional linear transformation gives
\[
 M^*(L_M(\nu_f))=
 \frac{d^{N+1}}{(C\zeta+D_0)^{N+2}} f(M\zeta)\zeta^{N-1}\,d\zeta .
\]
As a normalization check, \(M=mI\), \(m>0\), gives the same geodesic
as \(I\) with multiplier \(m^N\) from \(L_M\). The displayed factor
is likewise \((m^2)^{N+1}/m^{N+2}=m^N\). Summing over the triangular
representatives gives \((T_df)(\zeta)\zeta^{N-1}\,d\zeta\) by \eqref{eq:hecke}.
This proves \eqref{eq:period} and completes the proof of
Theorem~\ref{thm:direct}.

\section{The intersection-cohomology bound}\label{sec:upper}

It remains to exclude additional pure classes. We give the degree
estimate and the multiplicity calculation separately. The former
already suffices for the bound if one keeps both half-spins.
The latter explains why the extremal line is present in odd genus.

\begin{proposition}\label{prop:upper}
For every \(g\ge2\),
\[
 \dim\IH^{2g-2}(\A_g^{\Sat},\Q)\le p_{\rm dist}(g-1)+\dim S_{2g}.
\]
\end{proposition}

\begin{proof}
For \(g\le5\) this follows from \cite[Appendix, Theorem 32 and
the polynomial preceding it]{HT}. Suppose \(g\ge6\). We use the
level-one formula of Canning--Petersen--Ta\"ibi
\cite[\S7, Theorem 7.1]{CPT} with trivial coefficients.
Their Theorem 2.4 tabulates a range of weights through 23.
Theorem 7.1 describes the graded \(L^2\)-cohomology in arbitrary
rank, which has the Betti numbers of Satake intersection cohomology
by the Zucker theorem. Only the grading is needed here.

The calculation uses the endoscopic classification for the split
symplectic group. The qualification on p.~5 of \cite{CPT} concerns
the standard and nonstandard weighted fundamental lemmas for Lie
algebras over local fields of positive characteristic.
We use Halleck-Dub\'e's preprint \cite[Theorems 1.1 and 1.4]{HD}
for these inputs. We follow the deduction in \cite[\S1.14, p.~15]{HD}.
That passage applies Waldspurger's comparison (2009, \S\S7.3, 8.7)
to transfer the statements to characteristic zero in sufficiently large
residue characteristic, then his 2011 Theorem~3.8 to obtain the twisted
group statement. It explains why stabilization in M\oe glin--Waldspurger,
volume~II, \S X, uses this only outside a finite set of places, where
the test functions are hyperspecial. For each fixed datum one enlarges that set to
include the excluded characteristics. This suffices separately for
every \(g\). The period calculation uses none of this classification.

\smallskip
\noindent\emph{Parameters.}
Put \(D=g(g+1)/2\). The parameters for the trivial local system
are sums of blocks \(\pi_i[d_i]\) of sizes \(n_i d_i\), with
\(\pi_i\) self-dual level-one cuspidal on \(\GL_{n_i}\) and
\([d_i]\) denoting the \(d_i\)-dimensional irreducible of the
Arthur \(\SL_2\). Write \([d]\) alone for the block with trivial
\(\GL_1\) factor. In the notation of \cite[\S2]{CPT} the shifted
infinitesimal weights form the multiset
\begin{equation}\label{eq:strings}
 \left\{w+\frac{d_i-1}2-j:
    i,\ w\text{ a weight of }\pi_i,\ 0\le j<d_i\right\}
 =\{-g,-g+1,\ldots,g\}.
\end{equation}
There is one odd-dimensional block, numbered zero, with \(n_0\)
odd and \(d_0=2c+1\). For \(i>0\), \(n_i\) is even, and if \(d_i\)
is odd then \(4\mid n_i\) by the level-one orthogonal parity
condition \cite[Appendix, Definitions 4--5]{HT},
\cite[Definition 3.1.3 and Remark 3.1.4]{T}.
With \(r_i=\lfloor n_i/2\rfloor\) we have
\(\sum_i r_i d_i=g-c\), including the positive weights of \(\pi_0\).

\smallskip
\noindent\emph{Degrees.}
We adapt the estimate in the proof of \cite[Appendix, Theorem 33]{HT}
in the spin coordinates of \cite[\S7]{CPT}. Before taking the dual
in Theorem 7.1, write a character of \(\C^\times\) as \(z^a\bar z^b\).
For trivial coefficients its total exponent \(a+b\) gives the degree,
since positive real \(x\) acts after dualizing by \(x^{-k}\) in degree
\(k\) in \cite[(7.1)]{CPT}. Under the map \(\iota_{\R}\) there, take
one coordinate from each reciprocal pair in the standard representation.
Their exponent pairs are
\[
 \begin{array}{ll}
 (j,j), & 1\le j\le c,\\
 (w+b/2,-w+b/2), & w>0\text{ a weight of }\pi_i,\quad
                       b=d_i-1,d_i-3,\ldots,1-d_i .
 \end{array}
\]
Indeed the zero weight of \(\pi_0\) gives the first row. Each positive
\(w\) gives the character \((z/|z|)^{2w}\) multiplied by \(|z|^b\).
The positive first exponents in each block sum to \(D_i=|\tau_i|\)
in the notation of \cite{CPT}. For the second row, positivity follows
from disjointness of the strings for \(w\) and \(-w\) in
\eqref{eq:strings}. Hence \(\sum_iD_i=D\).

The formula assigns one tensor product per parameter. Its factors
are the spin representation for block zero and one prescribed
half-spin for each other block. In the full spin representation the
exponent pairs are
\[
 (D_i/2,D_i/2)+\tfrac12\sum_{\nu}\epsilon_\nu(a_\nu,b_\nu),
 \qquad \epsilon_\nu\in\{1,-1\},
\]
where \((a_\nu,b_\nu)\) runs over the coordinates of the block.
Indeed, in the exterior algebra model each subset of the coordinates
occurs once, with the half-determinant subtracted. The central lift
has squared character \((z\bar z)^{D_i}\), giving the displayed shift.
Dropping the parity restriction on the subsets can only enlarge the
possible contributions. Each string costs at most
\(\tfrac12\sum_b|b|=\lfloor d_i^2/4\rfloor\) in degree. Thus a contributing
degree is at least
\begin{equation}\label{eq:bound}
 D-\frac{c(c+1)}2-\sum_i r_i\lfloor d_i^2/4\rfloor
 \ \ge\ B(c):=D-\frac{c(c+1)}2-\frac{(g-c)^2}{4}.
\end{equation}
The inequality uses \(\sum_i r_id_i^2\le(\sum_i r_id_i)^2\).

\smallskip
\noindent\emph{The extremal blocks.}
For \(c=g\) only \([2g+1]\) occurs. Choosing the signs on
\((j,j)\) gives the degree polynomial
\(\prod_{j=1}^g(1+t^{2j})\), with coefficient \(p_{\rm dist}(g-1)\)
in degree \(2g-2\). The case \(c=g-1\) is impossible. Indeed
\(r_0d_0\) would have to vanish since \(d_0>1\), and every other
\(r_id_i\) is even. For \(0\le c\le g-3\), concavity bounds \(B(c)\)
below by the smaller of
\[
 B(0)=g(g+2)/4,\qquad B(g-3)=3g-21/4 .
\]
Both exceed \(2g-1\) for \(g\ge6\).

For \(c=g-2\) we have \(d_0=2g-3>2\), forcing \(r_0=0\).
The remaining size four forms one block, since each \(n_i d_i\)
for \(i>0\) is divisible by four. Its positive shifted weights
are \(g,g-1\). For a \(\GL_4\) block with \(d_i=1\) the first
bound in \eqref{eq:bound} is already
\(D-(g-2)(g-1)/2=2g-1\), since both strings have zero shift.
Thus in degree \(2g-2\) only the following possibility remains,
\begin{equation}\label{eq:packet}
 [2g-3]\oplus\pi[2],\qquad
 \pi\text{ of infinitesimal weights }\ \pm(g-\tfrac12).
\end{equation}
These \(\pi\) correspond to normalized level-one cusp eigenforms of
weight \(2g\) \cite[Appendix, Remark 4(i)]{HT}. There are at most
\(s\) of them, since distinct normalized eigenforms have distinct
systems of Fourier coefficients and are linearly independent.
In the full spin calculation each degree shift is nonzero
(\(\pm j\) and two choices of \(\pm1/2\)). Thus just one sign
pattern attains \(B(g-2)=2g-2\) for each such parameter.
\end{proof}

\subsection{The sign in odd genus}\label{sec:sign}
For \eqref{eq:packet} the two positions of the even block in
\((g,g-1,\ldots,1)\) are \(J_1=\{1,2\}\). Exactly one is even.
By the sign formula immediately preceding \cite[Theorem 2.4]{CPT}
and \cite[(4.7.3)]{T}, the half-spin sign is
\[
 u_1=(-1)^1\epsilon(1/2,\pi)^{\min(2,2g-3)}=-1.
\]
The root number occurs squared for \(g\ge3\), even when it is \(-1\).
In this block the exponent pairs are \((g,1-g),(g-1,-g)\).
After the twist by \(D_1/2=(2g-1)/2\) in both coordinates, equal
signs give \((2g-1,0),(0,2g-1)\). This is the positive half-spin
since it contains a first exponent \(D_1\) \cite[p.~29]{CPT}.
The selected negative half-spin, with opposite signs, gives
\((g-1,g-1),(g,g)\). Thus the degree polynomial of this parameter is
\[
 (t^{2g-2}+t^{2g})\prod_{j=1}^{g-2}(1+t^{2j}).
\]
There is an independent check on the parity choice. The geometric
lower bound and the full-spin upper bound force all \(s\) available
lowest lines to occur, even without computing the sign.

To decide degree \(2g-1\) as well, we must return to the possible
\(\GL_4\) block. By \cite[Propositions 3.5.2 and 6.2.1]{T},
the size-four orthogonal parameter with \(d_i=1\) and positive
weights \(g,g-1\) requires two level-one elliptic cusp forms,
one of weight \(g-(g-1)+1=2\). There is no such form. The remaining parameters have only even degrees, so
\(\IH^{2g-1}(\A_g^{\Sat},\Q)=0\) for \(g\ge6\).

Ta\"ibi's earlier Remark 6(ii) in the appendix to \cite[p.~46]{HT}
ascribes an odd-genus contribution in degree \(2g-1\) to this family
and asserts that degree \(2g-2\) is tautological in odd genus.
For odd \(g\ge9\) both assertions conflict with the later formula.
The strict range in Theorem 33 of that appendix is unaffected.
In genus nine \cite[Table 3]{CPT} lists \(\Delta_{17}[2]\oplus[15]\)
with first Tate term \(\mathbb L^8\), of degree sixteen. Formula~\eqref{eq:period} detects the
product in that degree modulo \(\RH^{16}(\A_9)\) on the open space.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Let \(X=\A_g^{\Sat}\) be the projective coarse compactification
and \(U\) its open moduli space. By \cite[Lemma 2(2)]{D},
\(\operatorname{Gr}^W_k\IH^k(X)\to\operatorname{Gr}^W_k\IH^k(U)\)
is surjective. In the boundary exact sequence the term following
\(\IH^k(U)\) has weights at least \(k+1\).
Here \(\IH^k(X)\) is pure. The open space is a rational homology
manifold, since a finite complex linear quotient has link a rational
homology sphere by transfer and preservation of orientation.
Thus \(\IH^k(U)=H^k(U,\Q)\), also the rational cohomology of the
stack by finiteness of stabilizers. It has weights at least \(k\),
so restriction maps onto \(W_k H^k(\A_g,\Q)\).

Take \(k=2g-2\). All the classes on the right of \eqref{eq:pure}
are algebraic, hence in this lowest weight. The square-free basis
of \cite[Theorem 13]{GKT} contributes \(p_{\rm dist}(g-1)\) of
them. Proposition~\ref{prop:rank} adds \(s\) independent classes.
Proposition~\ref{prop:upper} leaves no kernel and no room for
additional pure classes. This proves \eqref{eq:pure}, including
the asserted Hodge type.
\end{proof}

\section{Chow modularity in genus four}\label{sec:chow}

Write \(C_{g,d}\) for the rational Chow classes defining \(Z_{g,d}\),
including the same constant term. Conjecture 1 of \cite{GGL} asks
whether their series is modular before applying the cycle class map.
In genus four the space of modular forms is spanned by \(E_8\).
Thus the first positive coefficient would have to be \(20\lambda_3\).
Canning, Oprea and Pandharipande prove that the difference is killed by
\(\lambda_1\) and ask whether it vanishes \cite[Proposition 37 and
paragraph before its proof]{COP}. We prove the equality by finding a support
for \(\lambda_3\).

\begin{theorem}\label{thm:chow}
Let \(J\subset\A_4\) be the closed Jacobian locus. The kernel of
restriction to \(\A_4\setminus J\) in rational Chow codimension three
is precisely \(\Q\lambda_1^3\oplus\Q\lambda_3\). In particular,
in \(\mathrm{CH}^3(\A_4)_{\Q}\) one has
\[
 [\A_1\times\A_3]=20\lambda_3,\qquad
 \sum_{d\ge0} C_{4,d}q^d=\frac{\lambda_3}{24}E_8(q).
\]
In particular \(C_{4,d}=20\sum_{b\mid d} b^7\lambda_3\) for \(d>0\).
\end{theorem}

\begin{proof}
The locus \(J\) is the image of the
proper compact-type Torelli map \(t:\mathcal M_4^{\rm ct}\to\A_4\)
\cite[\S1.6]{IL}. It contains every decomposable fourfold, since
principally polarized factors of dimension at most three are products
of Jacobians. Put \(U=\A_4\setminus J\). The Schottky divisor has
class a nonzero multiple of \(\lambda_1\) \cite[proof of Proposition 37]{COP}.
Thus on \(U\) we have \(\lambda_1=0\) and also
\(\lambda_2=\lambda_1^2/2=0\) by Mumford's relation.

\smallskip
\noindent\emph{Quartics at the origin.}
Let \(\pi:X\to U\) be the universal abelian fourfold and
\(\mathbb E\) its Hodge bundle. Use the rigidified line bundle
\(L\) obtained by pulling the normalized Poincar\'e bundle back
along the graph of the polarization. It restricts to \(2\Theta\)
for any symmetric theta divisor. The bundle \(F=\pi_*L\) has rank
16, with no higher direct images. Its sections are even, as is seen
on the second-order theta basis. Let \(V\) consist of those vanishing
to order at least four at the origin, the system \(\Gamma_{00}\).
It has rank five by \cite[\S1.1]{I} since all fibres are indecomposable.
The even jets through order three have graded pieces
\(\mathcal O,\operatorname{Sym}^2\mathbb E\) by rigidification and
inversion. Their total rank is eleven, so evaluation is surjective and
\[
 [V]=[F]-[\mathcal O]-[\operatorname{Sym}^2\mathbb E]\quad\text{in }K_0(U).
\]

Here is the geometric input. By Izadi's theorem
\cite[Theorem 4(ii), Corollary 6.20]{I}, the degree-four terms of
these sections have no common projective zero on any fibre over \(U\).
On \(p:\mathbb P(\mathbb E^\vee)\to U\), parametrizing lines in the
tangent space at zero, evaluation in the chosen direction therefore gives
a surjection \(p^*V\to\mathcal O(4)\). With \(\xi=c_1(\mathcal O(1))\),
\begin{equation}\label{eq:quartic}
 0=c_5(p^*V^\vee\otimes\mathcal O(4))
   =\sum_{i=0}^5(-1)^i p^*c_i(V)(4\xi)^{5-i}.
\end{equation}

\smallskip
\noindent\emph{The coefficient of \(\lambda_3\).}
All calculations can be made on a neat level and descended by finite
transfer. For \(l=c_1(L)\), multiplication by two pulls \(l\) back
to \(4l\) and has degree \(4^4\). Thus \(\pi_*l^j=0\) for \(j\ne4\).
Grothendieck--Riemann--Roch gives
\[
 \operatorname{ch}(F)=16\,\operatorname{td}(\mathbb E^\vee)
                   =16\quad\text{through codimension three on }U .
\]
Indeed the Todd terms there involve only \(\lambda_1,\lambda_2\).
For Chern roots \(x_i\) of \(\mathbb E\),
\[
 \sum_{i\le j}(x_i+x_j)^3
 =8\sum_i x_i^3+3\Big(\sum_i x_i\Big)\Big(\sum_i x_i^2\Big).
\]
The lower power sums vanish. Newton's identities now give
\(c_1(V)=c_2(V)=0\) and \(c_3(V)=-8\lambda_3\).

The projective bundle formula gives \(p_*\xi^3=1\) and
\(p_*\xi^6=\lambda_3\), since the latter is the degree-three part of
\(1/c(\mathbb E^\vee)\). Multiply \eqref{eq:quartic} by \(\xi\)
and push down. The terms with \(i>3\) disappear, leaving
\[
 0=4^5\lambda_3-4^2c_3(V)=1152\lambda_3
 \quad\text{in }\mathrm{CH}^3(U)_{\Q}.
\]

\smallskip
\noindent\emph{Localization.}
The kernel contains \(\lambda_1^3\) and \(\lambda_3\).
They are independent by van der Geer's presentation
\cite[Theorem 1]{COP}. To bound the kernel from above, remove the
decomposable locus \(D\) first. On \(\A_4\setminus D\), the part of
\(J\) that remains is covered properly by \(\mathcal M_4\), since a
singular compact-type curve has decomposable Jacobian. Every
seven-cycle on \(J\setminus D\) lifts rationally to a seven-cycle on
\(\mathcal M_4\), by taking a closed point of the generic fibre over
each component, closing it up and dividing by the pushforward degree.
But \(\dim\mathrm{CH}^2(\mathcal M_4)_{\Q}\le1\) by Faber's
calculation \cite[Corollary 4.4]{DL}. Only the bound is needed.
It also follows from the vanishing of codimension two on the
nonhyperelliptic open \cite[Theorem 4.2 and \S4.5]{DL} and
irreducibility of the seven-dimensional hyperelliptic locus.

By localization the kernel on \(\A_4\setminus D\) thus has dimension
at most one. A second localization adds at most one dimension, since
the product loci of types \(1+3\) and \(2+2\) have dimensions seven
and six respectively. This proves the kernel assertion.
The product class lies in this kernel, so equals its tautological
projection \(20\lambda_3\) by \cite[Theorem 6, (9)]{CMOP}.

\smallskip
\noindent\emph{All degrees.}
We give the cycle argument in any genus, following
\cite[Proposition 18]{IL} and \cite[(38)--(39)]{GGL}. For a prime
\(p\), let \(H_p\) be unnormalized pull-push along isogenies
with polarization multiplier \(p\). Set
\[
 D_p=\frac{H_p}{\prod_{i=1}^{g-2}(1+p^i)}
                   -(p^{g-1}+p^g)\,\mathrm{id}.
\]
It acts on Hodge polynomials by \(1+p^{2g-1}\), since isogenies
identify Hodge bundles and \(H_p\) has degree \(\prod_{i=1}^g(1+p^i)\).
For \(j>0\) the identity in Chow is
\begin{equation}\label{eq:chowhecke}
 D_p C_{g,j}=C_{g,pj}+p^{2g-1} C_{g,j/p},
\end{equation}
where nonintegral indices give zero.

In fact split \(C_{g,pj}=R_0+R_1+R_2\) by the rank of \(u(E[p])\).
A lift through a multiplier-\(p\) isogeny is equivalent to choosing a
Lagrangian in \(A[p]\) containing this isotropic image. Indeed for
\(f:A'\to A\) the Lagrangian is \(\ker f^\dagger\).
The map \(f^\dagger u\) factors through \([p]\) exactly under that
containment, and the factor gives the unique lift since
\(ff^\dagger=[p]\). Passing to
the symplectic quotient \(u(E[p])^\perp/u(E[p])\) gives \(\prod_{i=1}^{g-r}(1+p^i)\) choices
in rank \(r\), by counting flags of a line in a Lagrangian.
Factoring through \([p]\) gives \(R_0=C_{g,j/p}\).
Marking a line in the kernel on \(E[p]\) gives
\(R_1+(p+1)R_0=(p+1)C_{g,j}\), since after quotienting by the line
one recovers a degree-\(j\) map with one of \(p+1\) incoming cyclic
covers. These are counts of finite \'etale choices on the labelled
stacks. After division by \(\prod_{i=1}^{g-2}(1+p^i)\), the weighted
sum is
\[
 R_2+(1+p^{g-1})R_1+(1+p^{g-1})(1+p^g)R_0
 = C_{g,pj}+(p^{g-1}+p^g)C_{g,j}+p^{2g-1}C_{g,j/p}.
\]
This gives \eqref{eq:chowhecke}.

Now \(C_{4,1}=20\lambda_3\). Induction using \eqref{eq:chowhecke}
gives \(C_{4,d}=20\lambda_3\sum_{b\mid d}b^7\), since the divisor
sums satisfy the same prime recurrence. This proves the theorem.
\end{proof}

\subsection*{A prime test for Chow modularity}
For \(s=\dim S_{2g}>0\), define \(B:M_{2g}(\Q)^\vee\to
\mathrm{CH}^{g-1}(\A_g)_{\Q}\) by \(B(a_j)=C_{g,j}\) for \(0\le j\le s\).
Modularity is equivalent to \(B(a_d)=C_{g,d}\) for all \(d\).
It suffices to check this at the primes and finitely many composites,
\[
 d=p\quad(p>s),\qquad d=pj\quad(p\le s,\ 1\le j\le s),
 \qquad p\text{ prime}.
\]
Indeed, for \(p\le s\), \eqref{eq:chowhecke} and \eqref{eq:hecke}
give \(D_pB=BT_p^\vee\) on the basis, including \(a_0\).
For \(p>s\), start at \(d=p\) and use these small-prime identities
to obtain \(C_{g,pj}=B(a_{pj})\) by induction on \(j\le s\), removing
one prime factor of \(j\) at a time. Thus \(D_pB=BT_p^\vee\) for
every prime. Induction from \(d=1\) now gives all coefficients.
When \(s=0\) the first positive coefficient alone suffices.
Theorem~\ref{thm:main} shows the differences are homologically trivial.

\section{The product locus in genus five}\label{sec:five}

On indecomposable
fivefolds \(\Gamma_{00}\) has rank sixteen, so its top Chern class
on the projectivized tangent bundle would push down to codimension
at least twelve. Instead we use a theorem of Carasca and Redigolo
on an open set from which the product locus itself has been removed.
The key is that this locus has exactly the dimension of the cycles
we want to compare. Canning, Oprea and Pandharipande prove the product
identity after pullback to curves of compact type \cite[Proposition 38]{COP}.
We prove it on the ambient moduli stack.

\begin{theorem}\label{thm:five}
For \(0\le k\le4\) the cycle map induces an isomorphism
\[
 \mathrm{CH}^k(\A_5)_{\Q}\ \xrightarrow{\ \sim\ }\ W_{2k}H^{2k}(\A_5,\Q).
\]
In particular \(\mathrm{CH}^4(\A_5)_{\Q}=\Q\lambda_1\lambda_3\oplus
\Q\lambda_4\), and in this group
\[
 [\A_1\times\A_4]=11\lambda_4,\qquad
 \sum_{d\ge0} C_{5,d}q^d=-\frac{\lambda_4}{24}E_{10}(q).
\]
\end{theorem}

\subsection{A diagonal argument with an omitted locus}
We use rational coefficients throughout. Take a smooth projective
complex variety \(Y\) of dimension \(n\), a finite group \(G\) acting
on it, and \(\bar X=Y/G\). Let \(V\subset X\subset\bar X\) be dense
opens. We distinguish the boundary \(F=\bar X\setminus X\) from
the omitted locus \(D=X\setminus V\). Write \(H^{\rm BM}_i\) for
Borel--Moore homology in degree \(i\).

\begin{lemma}\label{lem:diagonal}
Let \(1\le k\le n\), \(m=n-k\). Suppose
\begin{enumerate}
\item \(\dim D\le m\) and \(\mathrm{CH}_i(V)\) is finite-dimensional
 for \(0\le i\le m\),
\item \(W_{-2m}H^{\rm BM}_{2m}(F)\) is spanned by cycle classes.
\end{enumerate}
Then \(\mathrm{CH}_m(X)\to H^{\rm BM}_{2m}(X)\) is injective.
\end{lemma}

\begin{proof}
Let \(\alpha\) lie in the kernel. Close a representative in \(\bar X\).
Its class comes from \(H^{\rm BM}_{2m}(F)\) by localization. As
\(\bar X\) is a finite quotient of \(Y\), its homology in degree
\(2m\) is pure of weight \(-2m\). Strictness for weights lets us take
the preimage in \(W_{-2m}\). By (2) we can subtract a cycle on \(F\),
getting a homologically trivial lift \(\bar\alpha\) on \(\bar X\).

Write \(f:Y\to\bar X\) for the quotient map. Lift \(\bar\alpha\)
to \(Y\) by choosing components over its cycles and dividing by
their degrees, then average over \(G\). This gives \(a\in
\mathrm{CH}^k(Y)\) with \(f_*a=\bar\alpha\) and \({\rm cl}(a)=0\),
since pushforward identifies invariant rational homology with the
homology of the quotient.

Apply the Bloch--Srinivas argument to the graph of \(f\), with the
second factor restricted to \(V\), as in \cite[Lemmas 1--3]{L}.
In \(\mathrm{CH}_n(Y\times\bar X)\) this gives
\begin{equation}\label{eq:graph}
 [\Gamma_f]=\sum_j [T_j]\times z_j + R + S,
 \qquad
 \begin{cases}
  \operatorname{supp} R\subset T\times\bar X,\quad \dim T<k,\\
  \operatorname{supp} S\subset Y\times(\bar X\setminus V).
 \end{cases}
\end{equation}
Here are details of the truncation. Work over a countable algebraically
closed field \(K\subset\C\) defining the data and representatives
of bases in (1). For any integral \(K\)-subvariety \(T'\subset Y\)
of codimension \(i\le m\), the same representatives span
\(\mathrm{CH}_i(V_{K(T')})\). Indeed, embed \(K(T')\) in \(\C\)
over \(K\). Extension is injective with rational coefficients,
by spreading a rational equivalence over a smooth model and
specializing at a closed point, then taking the finite norm.
Starting with \(T'=Y\), restrict a remaining \(n\)-cycle on
\(T'\times V\) to the generic point of \(T'\). Subtract products
with the indicated \(i\)-cycles. The difference vanishes over an open
of \(T'\) and hence comes from lower-dimensional supports. Iterating
through \(i=m\) leaves first supports of dimension at most \(k-1\).
Take closures and use localization on the second factor to get
\eqref{eq:graph}.

Act on \(a\) by intersecting on the first factor and pushing to the
second, then restrict to \(X\). Products give zero, since the only
possible coefficients are degrees against \(a\). The term \(R\)
gives zero by moving \(a\) off \(T\). For the last term choose a cycle \(S_D\) on \(Y\times D\)
representing the restriction of \(S\) over \(X\) by pushforward.
For the two projections \(p_1,p_2\), form
\[
 b=(p_2)_*\big(p_1^*a\cap S_D\big)\in\mathrm{CH}_m(D).
\]
Here \(a\) acts as an operational class since \(Y\) is smooth,
and \(p_2\) is proper. Thus \({\rm cl}(b)=0\) in
\(H^{\rm BM}_{2m}(D)\) by compatibility with cap product and proper
pushforward. As \(\dim D\le m\), the \(m\)-dimensional components
are independent in top homology of \(D\). Thus \(b\) vanishes
even before pushforward to \(X\). The graph gives \(\alpha\), as desired.
\end{proof}

\subsection{The boundary in low codimension}
Take \(X\) to be the coarse space of \(\A_g\) and \(n=g(g+1)/2\).
Use a projective toroidal compactification with a regular fan,
obtained by projective subdivision. With the same fan at sufficiently
deep principal level one gets a smooth projective \(Y\), with quotient
\(\bar X\) at level one \cite[\S4]{HT}, \cite[\S3.1]{CPT}.
The central cusp lattices at principal level are scaled by the level,
so regularity is preserved. We use the usual rational identifications
for finite quotients. In particular coarse pushforward identifies
rational Chow groups of the stack and coarse space, compatibly with
homology. On the smooth stack the target in the lemma is identified
by duality with \(H^{2k}\).

\begin{lemma}\label{lem:boundary}
Condition (2) holds for every \(g\) and \(1\le k\le\min(5,n)\).
\end{lemma}

\begin{proof}
Stratify \(F\) by cones. For a stratum of codimension \(c\) in
\(\bar X\), only \(1\le c\le k\) matters by dimension. By duality
it suffices on this stratum to generate lowest weight cohomology in
degree \(2(k-c)\le8\) by algebraic cycles. Indeed one can then
close the cycles from an open stratum and continue on the complement
by the Borel--Moore exact sequence and strictness for weights.

For a cone of rank \(r\), put \(h=g-r\). The stratum is a finite
quotient of a split torus bundle over the \(r\)-fold fibre power
\(P\) of the universal abelian variety over \(\A_h\)
\cite[\S3.1]{CPT}, with a point as base for \(h=0\).
Finite pushforward and averaging preserve algebraicity. Lowest weight
on the bundle is pulled back from \(P\). Indeed for a punctured line
bundle in degree \(t\), the next term of the Gysin sequence is
\(H^{t-1}(P)(-1)\) of weights at least \(t+1\). Iterate for the torus.

For local systems on these stacks one can pass to neat level and
take finite-group invariants, also for the intermediate extension.
For \(\pi:P\to\A_h\) the summands of \(R^q\pi_*\Q\) are
\(\mathbb V_\mu(-b)\) with \(|\mu|+2b=q\), \(b\ge0\), by the exterior
algebra of \(r\) copies of the standard symplectic system
\cite[Lemma 4.1]{CPT}. The lowest weight of
\(H^p(\A_h,\mathbb V_\mu)\) is a quotient of
\(\IH^p(\A_h^{\Sat},\mathbb V_\mu)\) by the same weight argument
as in Section~\ref{sec:upper}, applied to the intermediate extension
of the pure variation. Equivalently, dualize the argument of
\cite[Proposition 4.4]{CPT}. For \(p+q\le8\) and \(\mu\ne0\)
this intersection cohomology is zero. Indeed \(p+|\mu|\le8\),
whereas the first exceptional weight in \cite[Theorem 2.4,
Tables 2--4]{CPT} is ten. We use Betti comparison for this vanishing
and the classification inputs discussed in Section~\ref{sec:upper}.

For \(\mu=0\) the lowest weight on \(\A_h\) in this range is generated
by Hodge Chern classes. For \(h\le5\) this follows from
\cite[Proposition 2 and Theorem 17]{HT}, since the entire Satake
intersection cohomology is the compact-dual summand, restricting to
the Hodge polynomials. For \(h\ge6\) use \(p<2h-2\).
The invariant fibre classes are generated by the polarizations and
pairwise Poincar\'e classes. Indeed the symplectic first fundamental
theorem spans the invariant tensors by pairings, and alternating gives
exactly these products. Each pairing lifts to an algebraic divisor on
\(P\), using half the pullback along the polarization for a diagonal
pair. Products with pullbacks of the base classes therefore realize
all lowest weight Leray pieces. Here Leray degenerates since fibrewise
multiplication by two acts by \(2^q\) on row \(q\). Strictness and the
finite filtration give the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:five}]
Remove the image of \(\A_1\times\A_4\) and the closure of the
following Prym locus. Take a smooth genus-six curve \(C\) admitting
a double cover of an elliptic curve. A nonzero point of
\(\operatorname{Pic}^0(C)[2]\) defines a second, connected \'etale
double cover \(\widetilde C\to C\). Take the Prym of this second cover.
On the remaining open \(V\), finite generation of rational Chow
follows from Carasca--Redigolo \cite[Theorem I.2]{CR} by restriction. We use their preprint in this
precise form. The extra hypothesis on \(\A_4\) in their Corollary 9.3
is used for the product locus, which has been removed here.
Finite generation implies finite dimension by bounded grading and
\(\mathrm{CH}^0(V)=\Q\).

The product locus has dimension \(1+10=11\). The second locus has
dimension at most ten. A double cover of an elliptic curve in genus
six has ten branch points, giving one modulus and ten points modulo
translation, with finitely many square roots and Prym structures.
Thus \(n=15\) and \(\dim D\le11\le15-k\) for \(k\le4\).
Lemmas~\ref{lem:diagonal} and~\ref{lem:boundary} give injectivity
for \(1\le k\le4\), and \(k=0\) is clear. Surjectivity onto lowest
weight follows from the Hodge monomials as above. The square-free
basis in codimension four gives the two displayed generators.
Finally \(M_{10}=\C E_{10}\), with
\(E_{10}=1-264\sum_{d>0}(\sum_{b\mid d} b^9)q^d\).
Cohomological modularity \cite[Theorem A]{GGL} and the constant
term \(-\lambda_4/24\) determine every coefficient. Injectivity
gives \(C_{5,d}=11(\sum_{b\mid d}b^9)\lambda_4\) for \(d>0\).
\end{proof}

\subsection{How far can the argument go?}
For \(k=g-1\), the two conditions of Lemma~\ref{lem:diagonal}
would imply Chow modularity in any genus by \cite[Theorem A]{GGL}.
In genus six only the first remains to be supplied for this method.
It asks for a dense open with complement of codimension at least
five and finite-dimensional rational Chow groups in dimensions
zero through sixteen.

There is an obstruction to doing this uniformly. For \(g=7\) or
\(g\ge9\), put \(p=4g-6\). Every dense open \(V\subset\A_g\)
has an infinite-dimensional rational Chow group in some dimension
\(i\le n-p\). Indeed \(\bar X\) has a nonzero class of type \((p,0)\)
by \cite[\S6.1, proof of Theorem 1.10]{CPT}. If the indicated groups
were finite-dimensional, \eqref{eq:graph} would hold with \(\dim T<p\)
by stopping at \(i=n-p\). Pull the class back to \(Y\) and apply
the graph. The products kill it by type, and \(R\) kills it by
restriction to a resolution of its first support. The action of \(S\)
factors in homology through \(H_{2n-p}(\bar X\setminus V)\).
It cannot yield a class of type \((p-n,-n)\), dual to type \((p,0)\),
as both Hodge indices on the homology of a proper variety of dimension
less than \(n\) are greater than \(-n\). Yet the graph returns the
original class times the degree of \(f\), a contradiction.
This rules out the finiteness hypothesis in these genera. The argument
does not decide the Chow identities for \(g\ge6\).

For example, the prime test of Section~\ref{sec:chow} gives a narrower
target in genus six. Write \(\Delta=\sum_{d\ge1}\tau(d)q^d\).
Using the basis \(E_4^3,\Delta\) of \(M_{12}\), the necessary and
sufficient identities, one for each prime \(p\), are
\[
 C_{6,p}=\tau(p)C_{6,1}+
 \frac{a_p(E_4^3)-720\tau(p)}{24}\lambda_5 .
\]
Already at \(p=2\) this asks whether
\(C_{6,2}+24C_{6,1}=8190\lambda_5\) in rational Chow.

\paragraph{AI assistance and review.}
ChatGPT (OpenAI) assisted with mathematical arguments, literature checks,
exposition, proof review and verification code.
OpenAI Codex also assisted with the direct period argument, the Chow arguments
in genera four and five and manuscript revision. The proof uses no computer calculation.

\end{document}